\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amssymb}
\usepackage{microtype}
\usepackage[margin=1.15in]{geometry}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}

\newtheorem{lemma}{Lemma}[section]
\newtheorem{corollary}[lemma]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[lemma]{Remark}
\numberwithin{equation}{section}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\T}{\mathcal{T}}
\newcommand{\Aut}{\operatorname{Aut}}
\newcommand{\Gal}{\operatorname{Gal}}
\newcommand{\eps}{\varepsilon}
\newcommand{\floor}[1]{\lfloor #1\rfloor}
\newcommand{\ceil}[1]{\lceil #1\rceil}

\title[Level kernels of the run-length decoding group]{Level kernels and Frattini subgroups\\ of the run-length decoding group of the Kolakoski sequence}
\author{Johnny Paglino}
\date{January 2027}

\begin{document}

\begin{abstract}
Iterated run-length decoding over two letters $p,q$, as in the Kolakoski sequence, is driven by a group of automorphisms of
the binary tree. Let $G$ be its closure, and let $S_n$ be the subgroup acting trivially on strings of length
$n$. For $p+q$ odd we prove that the Frattini subgroup of $S_n$ is exactly $S_{n+2}$, for every $n\ge0$, and we determine the
derived subgroup and the abelianisation of $S_n$ for $n\ge2$. It follows that every subgroup of index $2^k$ in $G$ contains
$S_{2k}$, and that $2k$ is optimal. So in an action with orbits of at most $2^k$ points, the action of an
element is determined by its effect on strings of length $2k$. The proof works for all integers $p,q$ with $p+q$ odd. For $(p,q)=(1,0)$, $G$ is the
profinite geometric iterated monodromy group of $((z-1)/(z+1))^2$, and we obtain all quadratic extensions in its tower of splitting fields over $\C(t)$.
The results concern the group and say nothing on the frequency of the letters in the sequence.
\end{abstract}

\maketitle

\section{Introduction}

To compute the Kolakoski sequence one decodes run lengths on many levels at once. The state of this computation is a string of letters, one for each level, and the input acts on the strings through a group. This paper answers a
basic question on this group: how many levels must one follow to know the effect of an element in a given action with finite orbits? For the closure of the group the answer is two levels for every factor $2$ in the size of the orbits, and this is optimal. The reason is an exact
description of the subgroups that act trivially on the first $n$ levels. The result concerns the group, not the sequence: the frequency of the letters and Dekking's conjecture stay open, and so do the main questions on the discrete group, which has further finite actions (Section~\ref{sec:not}), for instance whether it contains a nonabelian free group.

\subsection{The group}
The Kolakoski sequence $1221121221\ldots$ is the sequence over $\{1,2\}$ that starts with $1$ and equals the sequence of its own run
lengths~\cite{Oldenburger,Kolakoski}. More generally, a word over $\{p,q\}$ can be read as a list of run lengths of a new word over
$\{p,q\}$, once the first letter of the new word is chosen. Do this $n$ times. After part of the input has been read, the letters that come next on
the $n$ levels form a string of length $n$, and each further input letter permutes these strings. MacAulay~\cite{Mac} studied the finite group
$K_n$ of permutations that arises.

We write $0$ for $p$ and $1$ for $q$, so that strings are over $\{0,1\}$. Let $A$ and $B$ be the maps given by the input letters $p$ and $q$. When $p$ is read, the first level
writes a run of $p$ copies of its next letter, changes this letter, and sends the run to the second level as input. So
\begin{equation}\label{eq:AB}
  A(0w)=1A^p(w),\quad A(1w)=0B^p(w),\qquad B(0w)=1A^q(w),\quad B(1w)=0B^q(w).
\end{equation}
These are automorphisms of the infinite binary tree $\T$ whose vertices are the finite strings. The \emph{decoding group} is $\Gamma=\langle A,B\rangle$, and $K_n$ is its image on strings of length $n$.
If $p+q$ is even, the action is easy to describe~\cite[Remark~1]{Mac}. \emph{From now on $p+q$ is odd.} Let
\[
  G=\overline{\Gamma}\le\Aut(\T)
\]
be the closure, that is, the inverse limit of the groups $K_n$. This is a pro-$2$ group. Let $S_n$ be the \emph{level kernel}: the set of $g\in G$ that fix
all strings of length $n$. So $S_0=G$ and $G/S_n=K_n$.

\subsection{The question and the answer}
The level kernels play the role that congruence subgroups play for matrix groups over the integers. An element of $G/S_n$ can be computed by following $n$ levels, and no more. So the natural question is how much of $G$ is seen on a given number of
levels: if somebody hands us a finite quotient of $G$, or an action of $G$ on a finite set, how many levels of decoding must
we follow to compute it? We show that the answer depends only on the size, and we find it exactly. Two levels are needed for every factor $2$.

For a closed subgroup $Q$ of $G$ let $\Phi(Q)$ be its Frattini subgroup, the intersection of the open subgroups of index $2$ in $Q$, and let $Q'$ be the closed
subgroup generated by the commutators. Write $H=S_1$. For a string $v$ and $b\in H'$ let $b_v$ be the automorphism that acts as $b$ below $v$, that is $b_v(vw)=v\,b(w)$, and fixes all strings that do not begin with $v$. Put $H'_v=\{b_v:b\in H'\}$.

\begin{theorem}\label{thm:frattini}
Let $p+q$ be odd.
\begin{itemize}
\item[\textup{(a)}] $\Phi(S_n)=S_{n+2}$ for every $n\ge0$.
\item[\textup{(b)}] For $n\ge2$, the closed derived subgroup $S_n'$ is the direct product of the $2^{n-1}$ groups $H'_v$, where $v$ runs over the strings of length $n-1$.
\item[\textup{(c)}] For $n\ge1$, $S_n/S_n'\cong\Z_2^{\,2^{n-1}+1}$. So $S_n$ needs exactly $2^{n-1}+1$ topological generators.
\end{itemize}
\end{theorem}

For $n=0$ one has $G/G'\cong\Z/2\times\Z_2$ (Section~\ref{sec:tools}).

\begin{theorem}\label{thm:index}
Let $p+q$ be odd and $m,l\ge0$. Every closed subgroup of index $2^l$ in $S_m$ contains $S_{m+2l}$. If $l\ge1$, some open normal subgroup of $S_m$ with cyclic quotient of order $2^l$ does not contain $S_{m+2l-1}$.
In particular, every open subgroup of index $2^k$ in $G$ contains $S_{2k}$, and $2k$ is optimal for every $k\ge1$.
\end{theorem}

The subgroups in Theorem~\ref{thm:index} need not be normal. In terms of actions the result reads as follows.

\begin{theorem}\label{thm:actions}
Let $p+q$ be odd and $k\ge1$.
\begin{itemize}
\item[\textup{(a)}] If $G$ acts on a set and every orbit has at most $2^k$ points, then $S_{2k}$ acts trivially. The action need not be continuous, and the number of orbits does not matter.
\item[\textup{(b)}] If $n\ge2k$ and the finite group $K_n$ acts on a set with orbits of at most $2^k$ points, then the action factors through $K_n\to K_{2k}$.
\item[\textup{(c)}] The level $2k$ is optimal. For every $k\ge1$ there is a transitive continuous action of $G$ on $2^k$ points, with cyclic image, in which
$S_{2k-1}$ acts nontrivially. For $k\ge2$ there is also one with dihedral image of order $2^{k+1}$, in which the point stabilisers are not normal.
\end{itemize}
\end{theorem}

For positive $p,q$ part (b) says this: if two input words over $\{p,q\}$ have the same effect on the next letters of the first $2k$ levels, they have the same effect in
every action of every group $K_n$ on at most $2^k$ points.

\subsection{An application outside run lengths}
In \eqref{eq:AB} the numbers $p,q$ may be any integers, and Theorems~\ref{thm:frattini}--\ref{thm:actions} hold for all of them, with $p+q$ odd. For $(p,q)=(1,0)$ the group is known from
complex dynamics. Let
\[
  f(z)=\Bigl(\frac{z-1}{z+1}\Bigr)^2 .
\]
Its critical points $1$ and $-1$ have the finite orbits $1\mapsto0\mapsto1$ and $-1\mapsto\infty\mapsto1$. Let $K=\C(t)$, let $F_n$ be the splitting field of $f^n(z)=t$ over $K$, where $f^n$ is the $n$-th iterate, and let $F_\infty=\bigcup F_n$.

\begin{theorem}\label{thm:galois}
Let $n,l\ge0$.
\begin{itemize}
\item[\textup{(a)}] $F_{n+2}$ is the compositum of all quadratic extensions of $F_n$ inside $F_\infty$.
\item[\textup{(b)}] Every extension of $F_n$ of degree $2^l$ inside $F_\infty$ lies in $F_{n+2l}$. For $l\ge1$ some cyclic extension of this degree does not lie in $F_{n+2l-1}$.
\end{itemize}
\end{theorem}

This is a statement on the geometric group, over $\C(t)$. Over $\mathbb Q(t)$ the splitting fields may contain new constants, and we say nothing on that case. The theorem
uses one input that we quote: the recursion for the iterated monodromy group of $f$, from~\cite{BN,Bond}; see Section~\ref{sec:galois}. For $n=0$ part (a) can be seen directly. Here $F_1=\C(\sqrt t)$ and $F_2=\C(\sqrt t,\sqrt{1-t})$, and the three quadratic extensions of $K$
in $F_2$ are all those that are unramified outside $0,1,\infty$.

\subsection{What the results do not give}\label{sec:not}
The theorems are about the group of all decodings. They say nothing about which elements of the group occur, or how often, when the Kolakoski sequence is
read. It remains open whether the letters of the Kolakoski sequence have frequency $1/2$, and whether it contains every smooth word, that is, every finite word that occurs in a two-sided sequence over $\{1,2\}$ whose iterated sequences of run lengths are all sequences over $\{1,2\}$
(Dekking's conjecture~\cite{Dekking}). The structure of $G$ alone cannot decide questions of this kind. For all positive $p,q$ with $p+q$ odd the groups $G$ are conjugate in
$\Aut(\T)$ \cite[Theorem~3]{PagM}, so they have the same level structure. But by a recent theorem of Mitchell, Walton and Whittaker~\cite{MWW2} the space of two-sided smooth sequences over $\{1,8n\}$ is not minimal, for any $n\ge1$, while for $\{1,2\}$ minimality is open.

The theorems are also about the closure $G$. The discrete group $\Gamma$ has finite quotients that no level sees, among them a cyclic one of order $3$
(Section~\ref{sec:open}). For $\{1,2\}$ we do not know whether $\Gamma$ contains a nonabelian free group, nor whether it is amenable.

\subsection{Earlier work and novelty}\label{sec:history}
The groups $K_n$ are from MacAulay~\cite{Mac} (May 2026); the automata behind them go back to Shen~\cite{Shen}. MacAulay defined groups $J_n\supseteq K_n$ by a recursion, showed $|J_n|=2^{\ceil{(2^n+3n)/6}}$ and conjectured $J_n=K_n$. MacAulay also defined a limit
group and suggested that it is weakly regular branch.

Two papers prove the conjecture. Ours~\cite{PagM} (public since 20 December 2026) counts orders, and also shows that the closures for different positive pairs $p,q$ are conjugate. Liu~\cite{Liu} (26 December 2026)
gives a different proof, found independently according to that paper. Liu also proves that MacAulay's limit group is $G$, that $G$ is weakly regular branch, and that its Hausdorff dimension is $1/6$, and reports a formal proof in Lean of all but the dimension. We have no formal proof of the results of this paper. Liu
does not treat the Frattini subgroups, the derived subgroups of $S_n$, or subgroups and actions of given index.

Our tools are partly theirs. The element $x$ in \eqref{eq:x} and the characters $\chi$ and $d\,\eps$ of Section~\ref{sec:tools} are limits of MacAulay's elements $y_n$ and homomorphisms $\psi_n$ and $\Delta_n$ \cite[Theorems~1 and~2]{Mac}. Parts (a) and (b)
of Lemma~\ref{lem:sections} are MacAulay's recursion. Part (c) is equivalent to the equality of $G$ with MacAulay's limit group \cite[Theorem~2(a)]{Liu}, and Step~1 of its proof is the proof of Liu's Lemma~1(a), given there for positive $p,q$; our own earlier version was for $\{1,2\}$ only. We give short direct proofs.
What we add is the use of the two exponent sums separately, as $2$-adic characters of $H$, the description of $S_n$ by arrays that satisfy a torsion-free linear system, and the computation of $S_n'$ and $\Phi(S_n)$. The orders $|K_n|$ follow again from Theorem~\ref{thm:frattini}
(Corollary~\ref{cor:order}).

For $\{p,q\}=\{1,2\}$, Theorems~\ref{thm:frattini} to~\ref{thm:actions} have been public since 22 December 2026 in our note~\cite{PagQ}, and the cases $n=0,1$ of Theorem~\ref{thm:frattini}(a) since 19 December (Proposition~4.2 of the note in the folder \path{results/structure/smooth-hull} of the same repository, commit \texttt{68d0e12}). The note also treats normal subgroups of the
discrete group $\Gamma$.

Other recent work studies the smooth sequences themselves and not the group: their complexity~\cite{CH1,CH2,Henry}, letter and word frequencies~\cite{JMPR}, and the dynamics of the space of smooth sequences~\cite{MWW1,MWW2}. We use nothing from it in the proofs.

\emph{Related results on other groups.} That every subgroup of finite index, or every normal subgroup of $p$-power index, contains a level kernel is a congruence subgroup property. For groups acting on rooted trees it was studied by Bartholdi, Siegenthaler and Zalesskii~\cite{BSZ} and by Garrido and Uria-Albizuri~\cite{GU}. Bounds for the level are known for normal
subgroups of some branch groups (see~\cite{BM,KT} and the references there). They compare the level with the deepest level kernel that contains the subgroup, or with the level of an element in it, and not with the index. For $p$-adic groups there are classical
bounds of the level by the index, due to Lubotzky, see~\cite[Section~2]{FL}. That $\Phi(S_n)=S_{n+c}$ for all $n$ gives level $ck$ for index $p^k$ is elementary; what is specific to $G$ is the computation of $\Phi(S_n)$.

In arithmetic dynamics it matters whether the Frattini subgroup of an iterated Galois group is open (Benedetto, Ghioca, Juul and Tucker~\cite{BGJT}, Adams~\cite{Adams}). It has been computed for the arithmetic groups of $z^2-1$~\cite{ABCCF}, of $2/(z-1)^2$~\cite{EGKNU} and of $1/(z-1)^2$~\cite[Theorem~6.3]{EKO}; see also~\cite{Ejder}. These authors treat arithmetic and geometric groups and specialisations. We treat only a geometric group. None of these maps is conjugate to our $f$: in each of them both critical points are periodic or neither is, while for $f$ the point $1$ is periodic and $-1$ is not. We found no result on the Frattini subgroups of the level kernels for any of these groups.

To our knowledge Theorems~\ref{thm:frattini} to~\ref{thm:galois} are new, apart from our own note.

\subsection{Idea of the proof}
It is easy to see that squaring moves two levels down: if $g\in S_n$ then $g^2\in S_{n+2}$. So $\Phi(S_n)\subseteq S_{n+2}$. The point is the converse. The group $H$ is generated by two elements $x$ and $y$, and the exponent sums of $x$ and $y$
make sense on $H$ as $2$-adic integers. An element of $S_n$ acts below each of the $2^{n-1}$ strings of length $n-1$ by an element of $H$. So it has an array of $2^{n-1}$ pairs of exponent sums. We show that the
only constraints on this array are linear equations with no torsion, and that the elements with zero array are products of commutators of $S_n$. An element of $S_{n+2}$ has an array with even entries. Half of this array
is again allowed, so the element is a square times a product of commutators. The other theorems follow formally from $\Phi(S_n)=S_{n+2}$.

\section{Generators, exponent sums and squares}\label{sec:tools}

\emph{Conventions.} Products are read from right to left, $(gh)(w)=g(h(w))$, and $[a,b]=aba^{-1}b^{-1}$. We write $(u,v)$ for the automorphism that fixes the first letter and acts on the rest by $u$ after $0$ and
by $v$ after $1$. Such elements multiply coordinate by coordinate. For $g\in\Aut(\T)$ and a string $w$ of length $r$, the \emph{section} $g_w$ is the automorphism with $g(ww')=g(w)\,g_w(w')$. A
string of length $n$ is also called a vertex of level $n$.

Every closed subgroup of $\Aut(\T)$ is a pro-$2$ group, so $g^\lambda$ is defined for $\lambda\in\Z_2$. If $\lambda$ is a unit, then $g=(g^\lambda)^{1/\lambda}$; so $g^\lambda=h^\lambda$ implies $g=h$. For a pro-$2$ group
$Q$ the quotient by the closed subgroup generated by all squares is elementary abelian, so this subgroup is $\Phi(Q)$. It contains $Q'$, and $\Phi(Q_1)\subseteq\Phi(Q_2)$ if $Q_1\le Q_2$.

\subsection{Generators}
Fix integers $p,q$ with $t=p+q$ odd. Then $d=p-q$ is odd too. Let $s$ change the first letter and nothing else, and let $x$ be the automorphism with
\begin{equation}\label{eq:x}
  x=(sx^p,\,sx^q),\qquad y:=sxs=(sx^q,\,sx^p).
\end{equation}
This determines $x$ level by level. Then $A:=sx^p$ and $B:=sx^q$ satisfy $x^p=(A^p,B^p)$ and $x^q=(A^q,B^q)$, which is \eqref{eq:AB}. So $x=(A,B)$ and $y=(B,A)$.

\begin{lemma}\label{lem:gen}
$G$ is topologically generated by $s$ and $x$, and $H=S_1$ by $x$ and $y$. We have $G=H\rtimes\langle s\rangle$. All sections of elements of $G$ lie in $G$. The maps $(u,v)\mapsto u$ and $(u,v)\mapsto v$ from $H$ to $G$ are onto.
\end{lemma}
\begin{proof}
$A^{-1}B=x^{-p}x^{q}=x^{-d}$, and $d$ is a unit of $\Z_2$. So $G$ contains $x$ and $s=Ax^{-p}$. Conversely $A,B\in\langle s,x\rangle$. The elements of $\langle s,x\rangle$ that fix the first
letter form the subgroup $\langle x,y\rangle$ of index $2$, and $S_1$ is open, so $S_1$ is its closure. The sections of $s$ and $x$ at level $1$ are $1$, $A$, $B$, and a section of a product is a product of
sections. So all sections lie in $G$. The image of $H$ under either map is a closed group that contains $A$ and $B$.
\end{proof}

\begin{lemma}\label{lem:square}
If $g\in S_n$, $n\ge0$, then $g^2\in S_{n+2}$.
\end{lemma}
\begin{proof}
Let $n=0$. The set of $g\in\Aut(\T)$ whose two sections at level $1$ both change or both keep the first letter is a closed subgroup. It contains $s$ and $x$, hence $G$. The element $g^2$ fixes the first letter, and each of its two sections is a product of two sections of $g$ at level $1$. So it
keeps the next letter as well, and $g^2\in S_2$. For general $n$, the sections of $g\in S_n$ at the vertices of level $n$ lie in $G$, and those of $g^2$ are their squares.
\end{proof}

\subsection{Exponent sums}
The sum $\chi=i+j$ and the difference $\eps=i-j$ defined below are, up to the factor $d$ in $\eps$, MacAulay's homomorphisms in the limit (Section~\ref{sec:history}).
Let $E$ be the free group on two letters $\mathbf x,\mathbf y$, mapped to $H$ by $\mathbf x\mapsto x$, $\mathbf y\mapsto y$. For $w\in E$ let $i(w),j(w)$ be the exponent sums of $\mathbf x$ and $\mathbf y$.

\begin{lemma}\label{lem:div}
If $w\in E$ acts trivially on level $n\ge1$, then $2^{\floor{(n-1)/2}}$ divides $i(w)$ and $j(w)$.
\end{lemma}
\begin{proof}
Put $\chi=i+j$ on $E$. We also show that $2^{\floor{n/2}}$ divides $\chi(w)$. Use induction on $n$; for $n=1$ both claims are empty. Let $P=\langle\mathbf s,\mathbf x:\mathbf s^2=1\rangle$, which contains $E$ as a subgroup of index $2$ with $\mathbf y=\mathbf{sxs}$, and
extend $\chi$ to $P$ as the exponent sum of $\mathbf x$. Let $\varphi_0,\varphi_1\colon E\to P$ be the homomorphisms with
\[
  \varphi_0(\mathbf x)=\varphi_1(\mathbf y)=\mathbf{sx}^p,\qquad \varphi_1(\mathbf x)=\varphi_0(\mathbf y)=\mathbf{sx}^q .
\]
By \eqref{eq:x} they give the sections of $w$ after $0$ and after $1$.

Let $n\ge2$. Each of $A,B$ changes the first letter, and the sections of $w$ do not. So $\chi(w)$ is even. The words with $\chi$ even form the subgroup of $E$ generated by $\mathbf x^2,\mathbf{xy},\mathbf{yx}$. On it $\varphi_0$ and $\varphi_1$ have values in $E$, and
\begin{equation}\label{eq:table}
\begin{aligned}
 \mathbf x^2&\mapsto(\mathbf y^p\mathbf x^p,\ \mathbf y^q\mathbf x^q),\\
 \mathbf{xy}&\mapsto(\mathbf y^p\mathbf x^q,\ \mathbf y^q\mathbf x^p),\\
 \mathbf{yx}&\mapsto(\mathbf y^q\mathbf x^p,\ \mathbf y^p\mathbf x^q).
\end{aligned}
\end{equation}
In each line the exponent vectors $(i,j)$ of the two sections add up to $(t,t)$. So for all $w$ with $\chi(w)$ even
\begin{equation}\label{eq:sum}
  i(\varphi_0w)+i(\varphi_1w)=j(\varphi_0w)+j(\varphi_1w)=\tfrac12\,t\,\chi(w).
\end{equation}
By induction $2^{\floor{(n-2)/2}}$ divides the left side. As $t$ is odd, $2^{\floor{n/2}}$ divides $\chi(w)$. Next, $\chi(\varphi_0w)=p\,i(w)+q\,j(w)$ and $\chi(\varphi_1w)=q\,i(w)+p\,j(w)$.
By induction both are divisible by $2^{\floor{(n-1)/2}}$. The determinant $p^2-q^2=dt$ is odd, so $i(w)$ and $j(w)$ are divisible by the same power.
\end{proof}

By Lemma~\ref{lem:div}, $i$ and $j$ induce homomorphisms from the image of $H$ on level $n$ to $\Z/2^{\floor{(n-1)/2}}$, compatible for different $n$. So they define continuous homomorphisms $i,j\colon H\to\Z_2$ with $i(x)=j(y)=1$ and $i(y)=j(x)=0$. Put
\[
  \chi=i+j,\qquad \eps=i-j .
\]
Conjugation by $s$ exchanges $x$ and $y$. So $\chi(sgs)=\chi(g)$ and $\eps(sgs)=-\eps(g)$, and $\chi$ extends to a continuous homomorphism $G\to\Z_2$ with $\chi(s)=0$, $\chi(A)=p$, $\chi(B)=q$. Since $G$ is generated by $s$ and $x$ and $s^2=1$, the change of the first letter together with $\chi$ gives $G/G'\cong\Z/2\times\Z_2$.

\begin{lemma}\label{lem:ab}
$H'=\{h\in H:i(h)=j(h)=0\}$, and $(i,j)$ induces an isomorphism $H/H'\cong\Z_2^2$.
\end{lemma}
\begin{proof}
$H/H'$ is an abelian pro-$2$ group generated by the images of $x$ and $y$, so there is a surjection $\Z_2^2\to H/H'$. Followed by $(i,j)$ it is the identity of $\Z_2^2$. So both maps are isomorphisms.
\end{proof}

\section{Sections and arrays}\label{sec:arrays}

For the sources of the next lemma see Section~\ref{sec:history}.

\begin{lemma}\label{lem:sections}
Let $h=(u,v)\in H$.
\begin{itemize}
\item[\textup{(a)}] $t\,\chi(h)=\chi(u)+\chi(v)$ and $d\,\eps(h)=\chi(u)-\chi(v)$.
\item[\textup{(b)}] If $\chi(h)$ is odd, $u$ and $v$ both change the first letter. If $\chi(h)$ is even, then $u,v\in H$ and $\eps(u)+\eps(v)=0$.
\item[\textup{(c)}] Conversely, if $u,v\in H$ and $\eps(u)+\eps(v)=0$, then $(u,v)\in H$.
\end{itemize}
\end{lemma}
\begin{proof}
(a) All terms are continuous homomorphisms of $h$, and the formulas hold for $x=(A,B)$ and $y=(B,A)$.

(b) $A$ and $B$ change the first letter, so the claim on first letters holds for $x$ and $y$, hence on $H$. The group $\{h\in H:\chi(h)\text{ even}\}$ is open in $H$, and topologically generated by $x^2,xy,yx$. By \eqref{eq:table}, $\eps(u)+\eps(v)=0$ for these three elements, hence on the group.

(c) Let $N=\{v\in G:(1,v)\in H\}$. This is a closed subgroup of $G$. It is normal, because for $g\in G$ there is an element $(g',g)\in H$ by Lemma~\ref{lem:gen}, and conjugation by it sends $(1,v)$ to $(1,gvg^{-1})$.

\emph{Step 1: $yx\in N$.} We have $x^{-1}y=(A^{-1}B,B^{-1}A)=(x^{-d},x^{d})$. So $H$ contains $e:=(x^{-1}y)^{-1/d}=(x,x^{-1})$ and
\[
  xe^{-p}=(Ax^{-p},\,Bx^{p})=(s,\,sx^{t}).
\]
Its square is
\begin{equation}\label{eq:square}
  (1,\,sx^tsx^t)=(1,\,y^tx^t).
\end{equation}
So $y^tx^t\in N$, that is, $y^t=(x^{-1})^t$ in the pro-$2$ group $G/N$. As $t$ is odd, $y=x^{-1}$ in $G/N$.

\emph{Step 2: every $v\in H$ with $\eps(v)=0$ lies in $N$.} Let $M$ be the closed normal subgroup of $H$ generated by $yx$. By Step~1, $M\subseteq N$. The group $H/M$ is topologically generated by the image of $x$, so there is a surjection $\Z_2\to H/M$ with $1\mapsto xM$. Since $\eps(yx)=0$, $\eps$
induces a map $H/M\to\Z_2$, and it sends $xM$ to $1$. The composition $\Z_2\to H/M\to\Z_2$ is the identity, so $\eps$ is injective on $H/M$. Hence $\{v\in H:\eps(v)=0\}=M\subseteq N$.

\emph{Step 3.} Let $u,v\in H$ with $\eps(u)+\eps(v)=0$. By Lemma~\ref{lem:gen} there is an element $h=(u,v')\in H$. As $u$ keeps the first letter, (b) shows that $v'\in H$ and $\eps(v')=-\eps(u)=\eps(v)$. By Step~2, $v'^{-1}v\in N$. So
$(u,v)=h\cdot(1,v'^{-1}v)\in H$.
\end{proof}

If $u,v\in S_n$, $n\ge 1$, and $\eps(u)+\eps(v)=0$, then $(u,v)\in S_{n+1}$ by (c). In particular
\begin{equation}\label{eq:inv}
  g\in S_n,\ n\ge1\quad\Longrightarrow\quad (g,g^{-1}),\,(g^{-1},g)\in S_{n+1}.
\end{equation}

\subsection{Arrays}
Let $n\ge1$, and let $V_n$ be the set of the $2^{n-1}$ strings of length $n-1$. An element $g\in G$ is in $S_n$ if and only if it fixes all strings of length at most $n-1$ and its sections at these strings all lie in $H$. For $g\in S_n$ put
\[
  \alpha_n(g)=\bigl(i(g_v),j(g_v)\bigr)_{v\in V_n}\in(\Z_2^2)^{V_n}.
\]
This is a continuous homomorphism, because $g$ fixes the points of $V_n$.

Take any array in $(\Z_2^2)^{V_n}$. We define numbers $\chi_\tau,\eps_\tau\in\Z_2$ for all strings $\tau$ of length at most $n-1$. For $\tau\in V_n$ let $\chi_\tau=i+j$ and $\eps_\tau=i-j$, taken from the entry at $\tau$. For shorter $\tau$ let
\begin{equation}\label{eq:up}
  \chi_\tau=\tfrac1t(\chi_{\tau0}+\chi_{\tau1}),\qquad \eps_\tau=\tfrac1d(\chi_{\tau0}-\chi_{\tau1}).
\end{equation}
The array is \emph{balanced} if $\eps_{\tau0}+\eps_{\tau1}=0$ for all strings $\tau$ of length at most $n-2$. This is a system of homogeneous linear equations over $\Z_2$. Let $L_n$ be the set of balanced arrays.

\begin{lemma}\label{lem:arrays}
Let $n\ge1$.
\begin{itemize}
\item[\textup{(a)}] Elements $h_v\in H$ $(v\in V_n)$ are the sections at $V_n$ of an element of $S_n$ if and only if the array $(i(h_v),j(h_v))_v$ is balanced. So $\alpha_n(S_n)=L_n$.
\item[\textup{(b)}] $L_n$ is a free $\Z_2$-module of rank $2^{n-1}+1$. If $2a\in L_n$ for an array $a$, then $a\in L_n$.
\item[\textup{(c)}] For every $v\in V_n$ and $h\in H$ there is an element of $S_n$ with section $h$ at $v$.
\end{itemize}
\end{lemma}
\begin{proof}
(a) Let $g\in S_n$ and let $\tau$ have length at most $n-2$. Then $g_\tau$ and its two sections $g_{\tau0},g_{\tau1}$ lie in $H$. By Lemma~\ref{lem:sections}(a) the numbers of \eqref{eq:up} are $\chi_\tau=\chi(g_\tau)$ and $\eps_\tau=\eps(g_\tau)$. By Lemma~\ref{lem:sections}(b) the array is balanced. Conversely, let the array be balanced. Build $g$
from $V_n$ upwards, with $g_\tau=(g_{\tau0},g_{\tau1})$. If the two sections lie in $H$ and have the values of \eqref{eq:up}, then Lemma~\ref{lem:sections}(c) gives $g_\tau\in H$, and Lemma~\ref{lem:sections}(a) gives its values. At the root we get $g\in H$ all of whose sections at strings of length at most
$n-1$ lie in $H$, so $g\in S_n$. Finally, every pair in $\Z_2^2$ is $(i(h),j(h))$ for some $h\in H$, by Lemma~\ref{lem:ab}.

(b) The equations are homogeneous and $\Z_2$ has no torsion; this gives the second claim. $L_n$ is a submodule of a free module of finite rank over $\Z_2$, so it is free. We have $L_1=\Z_2^2$. For $n\ge2$, $L_n$ is the kernel of the map $(a,a')\mapsto\eps(a)+\eps(a')$ on
$L_{n-1}\oplus L_{n-1}$, where $\eps(a)$ is the value of $\eps$ at the root. This map is not zero: by Lemma~\ref{lem:square} some power $x^{2^c}$ lies in $S_{n-1}$, and $\eps(x^{2^c})=2^c$. So $\operatorname{rank}L_n=2\operatorname{rank}L_{n-1}-1$, which gives $2^{n-1}+1$.

(c) Start with $h\in S_1$ and apply \eqref{eq:inv} $n-1$ times, along the path from $v$ to the root.
\end{proof}

\section{Proof of Theorem \ref{thm:frattini}}\label{sec:proofA}

\subsection{Parts (b) and (c)}
Let $n\ge2$, and let $Z_n$ be the kernel of $\alpha_n$. The zero array is balanced. So by Lemmas~\ref{lem:ab} and~\ref{lem:arrays}(a), $Z_n$ consists of all elements that fix $V_n$ and have arbitrary sections in $H'$ there. In other words, $Z_n$ is the direct product of the groups $H'_v$, $v\in V_n$. Since $S_n/Z_n\cong L_n$ is abelian, $S_n'\subseteq Z_n$. We
fix $v\in V_n$ and show that $H'_v\subseteq S_n'$.

\emph{Step 1.} Let $R$ be the closed subgroup of $H'$ generated by the commutators $[b,h]$ with $b\in H'$, $h\in H$. \emph{Then $c_v\in S_n'$ for all $c\in R$.} For $b\in H'$ and $h\in H$ take $g\in S_n$ with section $h$ at $v$, by Lemma~\ref{lem:arrays}(c). Then $b_v\in Z_n\subseteq S_n$ and $[b_v,g]=[b,h]_v$.

\emph{Step 2. With $c=[x,y]$ we have $c_v\in S_n'$.} Let $v=v^*0$; for $v=v^*1$ reverse the coordinates in the two pairs that follow. Put
\[
  U=(x,x^{-1}),\qquad Y=(yx,1).
\]
Both lie in $H$ by Lemma~\ref{lem:sections}(c), since $\eps(x)+\eps(x^{-1})=0=\eps(yx)$. So they lie in $S_2$. Since $[x,yx]=x\cdot yx\cdot x^{-1}\cdot x^{-1}y^{-1}=[x,y]$, we have $[U,Y]=(c,1)$. If $n=2$, then $v^*$ is empty and $[U,Y]=c_v$.

Let $n\ge3$ and $v^*=v^{**}0$; again, for $v^*=v^{**}1$ reverse the coordinates in the two pairs that follow. By Lemma~\ref{lem:sections}(a)
\[
  \eps(U)=\tfrac1d\bigl(\chi(x)-\chi(x^{-1})\bigr)=\tfrac2d,\qquad \eps(Y)=\tfrac1d\bigl(\chi(yx)-\chi(1)\bigr)=\tfrac2d .
\]
(For $v=v^*1$ both values are $-2/d$.) The two values are equal, so the same element $U^{-1}$ balances both:
\[
  U_1=(U,U^{-1}),\qquad Y_1=(Y,U^{-1})
\]
lie in $H$, hence in $S_3$, and $[U_1,Y_1]=([U,Y],1)$. Moreover $\chi(U)=0$, and so $\chi(U_1)=\eps(U_1)=0$ by Lemma~\ref{lem:sections}(a). Therefore $(U_1,1)$ and $(1,U_1)$ lie in $H$ and have $\chi=\eps=0$ again. Repeating this up to the root, we get $U_2\in S_n$ with section $U_1$ at $v^{**}$ and trivial
sections at the other strings of the same length $n-3$. By \eqref{eq:inv}, used $n-3$ times, there is $Y_2\in S_n$ with section $Y_1$ at $v^{**}$. Then $[U_2,Y_2]$ has section $[U_1,Y_1]$ at $v^{**}$ and is trivial elsewhere. So $[U_2,Y_2]=c_v$.

\emph{Step 3.} In $H/R$ all commutators are central. So the commutator map of $H/R$ is bilinear and continuous, and $H/R$ is topologically generated by the images of $x$ and $y$. Hence $H'/R$ is topologically generated by the image of $c$. The set of $b\in H'$ with $b_v\in S_n'$ is a closed subgroup that contains $R$ and $c$, so it is
$H'$. This proves (b), and $S_n'=Z_n$.

For $n\ge2$, (c) follows from $S_n/S_n'=S_n/Z_n\cong L_n$ and Lemma~\ref{lem:arrays}(b). For $n=1$ it is Lemma~\ref{lem:ab}. The minimal number of topological generators of a pro-$2$ group is the rank of its largest elementary abelian quotient. Here this is $2^{n-1}+1$. \qed

\subsection{Part (a)}
By Lemma~\ref{lem:square},
\begin{equation}\label{eq:easy}
  \Phi(S_n)\subseteq S_{n+2}\qquad(n\ge0).
\end{equation}

\emph{$n=0$.} $G$ is topologically generated by two elements, so $\Phi(G)$ has index at most $4$. On strings of length $2$, $s$ changes the first letter only, and $x$ and $y$ change the second letter only. So $S_2$ has index $4$, and $\Phi(G)=S_2$ by \eqref{eq:easy}.

\emph{$n=1$.} We show
\begin{equation}\label{eq:S3}
  S_3=\{h\in H:i(h)\text{ and }j(h)\text{ are even}\}=\Phi(H).
\end{equation}
Let $h=(u,v)\in S_3$. Then $u,v\in S_2$, so $\chi(u)$ and $\chi(v)$ are even by Lemma~\ref{lem:sections}(b). As $\chi(u)=p\,i(h)+q\,j(h)$ and $\chi(v)=q\,i(h)+p\,j(h)$, and the determinant $dt$ is odd, $i(h)$ and $j(h)$ are even. If $i(h)$ and
$j(h)$ are even, then $h\in x^{i(h)}y^{j(h)}H'$ by Lemma~\ref{lem:ab}, and so $h\in\Phi(H)$. Finally $\Phi(H)\subseteq S_3$ by \eqref{eq:easy}.

\emph{$n\ge2$.} Let $g\in S_{n+2}$. For $v\in V_n$ the section $g_v$ lies in $S_3$, because $v$ has length $n-1$. By \eqref{eq:S3} all entries of $\alpha_n(g)$ are even, so $\alpha_n(g)=2a$ for an array $a$. By Lemma~\ref{lem:arrays}(b), $a\in L_n$. So there is $h\in S_n$ with $\alpha_n(h)=a$, and
$gh^{-2}\in Z_n=S_n'$ by part (b). Hence $g\in\Phi(S_n)$. With \eqref{eq:easy} this proves (a). \qed

\section{Subgroups and actions}\label{sec:proofBC}

\begin{proof}[Proof of Theorem~\ref{thm:index}]
\emph{The bound.} Let $J$ be a closed subgroup of index $2^l$ in $S_m$. It is open, so it contains an open normal subgroup of $S_m$. In a finite $2$-group every proper subgroup lies in a subgroup of index $2$. So there is a chain $S_m=J_0>J_1>\dots>J_l=J$ in which all indices are $2$. We show $S_{m+2r}\subseteq J_r$ by induction on $r$. For $r=0$
this is clear. If it holds for $r$, then
\[
  J_{r+1}\supseteq\Phi(J_r)\supseteq\Phi(S_{m+2r})=S_{m+2r+2}.
\]

\emph{Optimality.} Let $l\ge1$. For $m=0$ let $\kappa=\chi\colon G\to\Z_2$ and $g=x\in S_1$, so $\kappa(g)=1$. Let $m\ge1$. We first show that $S_{m+1}\ne S_{m+2}$. Let $r\ge0$. By Lemma~\ref{lem:square}, $x^{2^r}\in S_{2r+1}$ and $(xy)^{2^r}\in S_{2r+2}$; here $xy\in S_2$ by Lemma~\ref{lem:sections}(b), since $\chi(xy)$ is even. On the other hand
\begin{equation}\label{eq:strict}
  x^{2^r}\notin S_{2r+2},\qquad (xy)^{2^r}\notin S_{2r+3}.
\end{equation}
Indeed, if $\kappa$ is a continuous homomorphism from $Q$ to $\Z_2$, then $\kappa(\Phi(Q))\subseteq2\kappa(Q)$. By Theorem~\ref{thm:frattini}(a), $S_{2r+2}$ is the $(r+1)$-st iterated Frattini subgroup of $S_0$, and $S_{2r+3}$ is that of $S_1$. So $\chi(S_{2r+2})$ and $i(S_{2r+3})$ lie in $2^{r+1}\Z_2$, while $\chi(x^{2^r})=i((xy)^{2^r})=2^r$. This proves \eqref{eq:strict}, and with it the claim.

Take $g\in S_{m+1}\setminus S_{m+2}$. Since $S_{m+2}=\Phi(S_m)$ is generated by $S_m'$ and the squares, the image of $g$ in the free $\Z_2$-module $S_m/S_m'$ is not divisible by $2$. So there is a continuous homomorphism $\kappa\colon S_m\to\Z_2$ with $\kappa(g)=1$.

In both cases $g\in S_{m+1}$ and $\kappa(g)=1$. By Lemma~\ref{lem:square}, $g^{2^{l-1}}\in S_{m+2l-1}$, and $\kappa(g^{2^{l-1}})=2^{l-1}\not\equiv0\bmod 2^l$. So the kernel of $\kappa$ modulo $2^l$ is an open normal subgroup of $S_m$ with cyclic quotient of order $2^l$, and it does not contain $S_{m+2l-1}$. The last sentence of the theorem is the case $m=0$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:actions}]
(a) The stabiliser of a point has finite index. By a theorem of Serre, every subgroup of finite index in a topologically finitely generated pro-$p$ group is open~\cite[Theorem~1.17]{DDMS}. (If the action is continuous, this is clear.) So its index, the size of the orbit, is a power $2^l$ of $2$, and $l\le k$. By Theorem~\ref{thm:index} the stabiliser contains $S_{2l}\supseteq S_{2k}$.

(b) The action of $K_n$ is an action of $G$ through $G\to K_n$. By (a), $S_{2k}$ acts trivially, and $G/S_{2k}=K_{2k}$.

(c) \emph{Cyclic image.} Let $g\in G$ act on $\Z/2^k$ by $u\mapsto u+\chi(g)$. Then $x^{2^{k-1}}\in S_{2k-1}$ by Lemma~\ref{lem:square}, and it acts nontrivially.

\emph{Dihedral image.} Let $k\ge2$. Let $h\in H$ act on $\Z/2^k$ by $u\mapsto u+\eps(h)$, and $s$ by $u\mapsto-u$. Since $\eps(shs)=-\eps(h)$ and $G=H\rtimes\langle s\rangle$, this is a continuous action of $G$. It is transitive, since $\eps(x)=1$, and its image is the dihedral group of order $2^{k+1}$. The same element
$x^{2^{k-1}}$ acts nontrivially. The image of the stabiliser of $u_0$ is generated by the reflection $u\mapsto2u_0-u$. For $u_0$ and $u_0+1$ these reflections differ, since $2\not\equiv0\bmod2^k$. So the stabilisers are not normal.
\end{proof}

\begin{corollary}\label{cor:order}
$|S_n/S_{n+2}|=2^{2^{n-1}+1}$ for $n\ge1$, and $|K_n|=2^{\ceil{(2^n+3n)/6}}$ for $n\ge1$.
\end{corollary}
\begin{proof}
The first claim follows from Theorem~\ref{thm:frattini}(a) and (c). We have $|K_1|=2$ and $|K_2|=4$, which agrees with the formula. Since $\frac16(2^{n+2}+3(n+2))-\frac16(2^n+3n)=2^{n-1}+1$ is an integer, the formula follows for all $n$ by induction in steps of $2$.
\end{proof}

With MacAulay's inclusion $K_n\subseteq J_n$ and the formula for $|J_n|$ \cite[Theorem~2, Corollary~2]{Mac} this gives another proof of $K_n=J_n$.

\begin{corollary}\label{cor:intrinsic}
$S_{2m}$ is the $m$-th iterated Frattini subgroup of $G$. So every automorphism of the abstract group $G$ maps $S_{2m}$ to itself, for every $m$.
\end{corollary}
\begin{proof}
The first claim is Theorem~\ref{thm:frattini}(a). By the theorem of Serre quoted above, every automorphism of the abstract group $G$ is continuous.
\end{proof}

So the even levels can be read off from the group $G$ alone, without the tree.

\begin{corollary}\label{cor:generate}
Let $n\ge0$. A closed subgroup $J$ of $S_n$ with $JS_{n+2}=S_n$ is equal to $S_n$.
\end{corollary}
\begin{proof}
Otherwise $J$ lies in an open subgroup of index $2$ in $S_n$. This subgroup contains $J$ and $\Phi(S_n)=S_{n+2}$, so it contains $JS_{n+2}=S_n$, a contradiction.
\end{proof}

\begin{remark}[Two comparisons]
The number of levels per factor $2$ depends on the group. The binary odometer $a$, with $a(0w)=1w$ and $a(1w)=0a(w)$, generates a group with closure $\Z_2$ and level kernels $2^n\Z_2$. There the Frattini subgroup of the $n$-th level kernel is the $(n+1)$-st, and
index $2^k$ corresponds to level $k$. Lemma~\ref{lem:square} fails, because only one of the two sections of $a$ changes its first letter. In the full group $\Aut(\T)$ there is no bound at all: for each $n$ the parity of the number of strings of length $n$ after which the next letter is changed is a
homomorphism onto $\Z/2$. So there are subgroups of index $2$ that contain the $(n+1)$-st level kernel but not the $n$-th, for every $n$.
\end{remark}

\section{The iterated monodromy group}\label{sec:galois}

Let $f(z)=\bigl(\frac{z-1}{z+1}\bigr)^2$. The set $\{0,1,\infty\}$ contains the critical values of all iterates $f^n$. Fix a base point $t_0$ outside this set. Then $f^{-n}(t_0)$ has $2^n$ points, and these points for all $n$ are the vertices of a binary tree, in which $z$ is joined to $f(z)$. The fundamental group of $\C\setminus\{0,1\}$ acts
on this tree by monodromy. The image is the iterated monodromy group of $f$, see~\cite{Nek}. On level $n$ it is the monodromy group of $f^n$, and this is the Galois group of the splitting field $F_n$ of $f^n(z)=t$ over $K=\C(t)$. So
$\Gal(F_\infty/K)$ is the closure of the iterated monodromy group, and $\Gal(F_\infty/F_n)$ is the kernel on level $n$.

We quote the following from~\cite{Bond}, automaton number $2853$; the generators there are derived from those of Bartholdi and Nekrashevych~\cite{BN}. For a suitable labelling of the tree by strings, the iterated monodromy group of $f$ is generated by the automorphisms $a,b$ with
\[
  a(0w)=1w,\quad a(1w)=0w,\qquad b(0w)=1\,b(w),\quad b(1w)=0\,a(w).
\]
Here $a=s$. The element $sb$ fixes the first letter and has the sections $b=s(sb)$ and $a=s$. This is the recursion \eqref{eq:x} for $x$ with $(p,q)=(1,0)$. So $\langle a,b\rangle=\langle s,x\rangle$, and $\Gal(F_\infty/K)$ is the group $G$ for $(p,q)=(1,0)$, acting on the same tree. The labelling matters only up to conjugation in $\Aut(\T)$, which preserves the level kernels.

\begin{remark}\label{rem:recursion}
Other choices of generators and of the labelling give recursions that look different. Godillon~\cite{God} finds generators $a=s$ and $b$ such that $sb$ fixes the first letter and has the sections $s$ and $b^{-1}$. Then $x=(sb)^{-1}=(s,b)=(s,sx^{-1})$, which is \eqref{eq:x} with $(p,q)=(0,-1)$. Our theorems cover this form too. The orders $2^0,2^1,2^2,2^3,2^5,2^8,2^{14},2^{25},2^{47}$ of the
groups on levels $0$ to $8$ listed in~\cite{Bond} agree with Corollary~\ref{cor:order}.
\end{remark}

\begin{proof}[Proof of Theorem~\ref{thm:galois}]
By Galois theory the finite extensions of $F_n$ inside $F_\infty$ correspond to the open subgroups of $\Gal(F_\infty/F_n)=S_n$, and the degree is the index. The compositum of all quadratic ones corresponds to the intersection $\Phi(S_n)$ of the open subgroups of index $2$, and this is $S_{n+2}=\Gal(F_\infty/F_{n+2})$ by Theorem~\ref{thm:frattini}(a). Part (b)
is Theorem~\ref{thm:index}.
\end{proof}

\section{Open questions}\label{sec:open}

\begin{itemize}
\item \emph{The discrete group.} Theorem~\ref{thm:index} applies to every subgroup of $\Gamma$ that contains some $\Gamma\cap S_n$. Which subgroups of $\Gamma$ of finite index have this property? Not all: since $\chi(A)=p$ and $\chi(B)=q$, $\chi$ maps $\Gamma$ onto $c\Z$ with $c=\gcd(p,q)$. So $\Gamma$ has cyclic quotients of every finite order, while all $K_n$ are $2$-groups. For $\{1,2\}$ every normal subgroup of $\Gamma$ of $2$-power
index has the property~\cite[Theorem~B]{PagQ}; that proof needs more and is not repeated here. For other pairs we do not know.
\item \emph{Free subgroups and amenability.} For $\{p,q\}=\{1,2\}$ the group $\Gamma$ contains a free abelian group of rank two~\cite{PagG}. Does it contain a nonabelian free group? Is it amenable? For instance, is the subgroup generated by $B^4$ and $AB^3A$ free? The results of this paper cannot decide this. The group $\langle s,x\rangle$ for $(p,q)=(1,0)$ is amenable, because it is generated by a bounded automaton~\cite{BKN}, and its closure is conjugate in $\Aut(\T)$ to the group $G$ for
$\{1,2\}$~\cite[Theorem~3]{PagM}. So nothing that is visible in the closure alone can show that $\Gamma$ is not amenable.
\item \emph{Counting.} How many subgroups of index $2^k$ in $G$ do not contain $S_{2k-1}$? For $\{1,2\}$ and $k=1,2,3$ a computation gives $2$, $6$ and $44$~\cite{PagQ}.
\end{itemize}

\section{Availability and use of AI}\label{sec:availability}

\emph{Availability.} For $\{p,q\}=\{1,2\}$ the results come from a note in the author's public repository
\begin{center}
\url{https://github.com/paglijoh-code/kolakoski-results}
\end{center}
Theorems~\ref{thm:frattini}, \ref{thm:index} and \ref{thm:actions} are Theorems D, E and F(a), (c) of version 2 of the note in the folder \path{results/structure/decoding-group-quotients} (commit \texttt{4da2786}, 22 December 2026, 06:08 UTC). They have not changed since. The folder also has
programs that test the statements for small levels. For this paper the proofs were rewritten for all integers $p,q$ with $p+q$ odd. New against the note are this generality, the optimality in Theorem~\ref{thm:index} for $m\ge1$, Theorem~\ref{thm:actions}(b), Corollary~\ref{cor:generate}, and Theorem~\ref{thm:galois}. As a test,
Theorem~\ref{thm:frattini}(a), the ranks in (c) and the orders in Corollary~\ref{cor:order} were computed for ten pairs $p,q$, among them $(1,2)$, $(2,3)$, $(1,0)$, $(0,-1)$ and $(-3,4)$: the first two in the group on level $7$, the orders up to level $8$. No proof depends on a computation.

\emph{Use of AI.} The results were discovered with AI research tools, directed by the author. The text of this paper was written mainly by AI tools.

\emph{Checks.} According to the note, its Theorems D, E and F were checked by an independent reader, and a further independent referee read the complete text of version 2. They found no gap, and the repairs they asked for were made. These readers were AI systems, not people.
A further blind AI referee read the present text, rebuilt every proof for all $p,q$ with $p+q$ odd, and found no gap. No theorem had to be changed. The repairs this referee asked for, most of them in the credit to earlier work, were made. No person has checked the proofs line by line, and there has been no peer review by a journal.

\emph{Formal proof.} There is no formal proof of the theorems of this paper.

\emph{Reading.} The author has read the abstract and the introduction, and relies on the checks described above for the proofs. The author's ORCID is \href{https://orcid.org/0009-0004-6768-9612}{0009-0004-6768-9612}.


\begin{thebibliography}{99}

\bibitem{Adams} O. Adams, \emph{Semiconjugacy and self-similar subgroups of pfIMGs}, preprint, 2025, \href{https://arxiv.org/abs/2508.12122}{arXiv:2508.12122}.

\bibitem{ABCCF} F. Ahmad, R. L. Benedetto, J. Cain, G. Carroll, L. Fang, \emph{The arithmetic basilica: a quadratic PCF arboreal Galois group}, J. Number Theory, 2021, \href{https://doi.org/10.1016/j.jnt.2021.10.004}{doi:10.1016/j.jnt.2021.10.004}; arXiv:1909.00039.

\bibitem{BKN} L. Bartholdi, V. A. Kaimanovich, V. V. Nekrashevych, \emph{On amenability of automata groups}, Duke Math. J. \textbf{154} (2010), 575--598; \href{https://arxiv.org/abs/0802.2837}{arXiv:0802.2837}.

\bibitem{BN} L. Bartholdi, V. Nekrashevych, \emph{Thurston equivalence of topological polynomials}, Acta Math. \textbf{197} (2006), 1--51; \href{https://arxiv.org/abs/math/0510082}{arXiv:math/0510082}.

\bibitem{BSZ} L. Bartholdi, O. Siegenthaler, P. Zalesskii, \emph{The congruence subgroup problem for branch groups}, Israel J. Math., \href{https://doi.org/10.1007/s11856-011-0086-5}{doi:10.1007/s11856-011-0086-5}; arXiv:0902.3220.

\bibitem{BGJT} R. L. Benedetto, D. Ghioca, J. Juul, T. J. Tucker, \emph{Specializations of iterated Galois groups of PCF rational functions}, preprint, 2023, \href{https://arxiv.org/abs/2309.00840}{arXiv:2309.00840}.

\bibitem{Bond} I. Bondarenko, R. Grigorchuk, R. Kravchenko, Y. Muntyan, V. Nekrashevych, D. Savchuk, Z. \v{S}uni\'c, \emph{Classification of groups generated by $3$-state automata over a $2$-letter alphabet}, preprint, 2008, \href{https://arxiv.org/abs/0803.3555}{arXiv:0803.3555}.

\bibitem{BM} K. Bou-Rabee, A. Myropolska, \emph{Groups with near exponential residual finiteness growth}, preprint, 2015, \href{https://arxiv.org/abs/1509.01372}{arXiv:1509.01372}.

\bibitem{CH1} J. Cassaigne, R. Henry, \emph{The complexity of smooth words over binary alphabets}, European J.
Combin. \textbf{141} (2027), 104493; \href{https://arxiv.org/abs/2603.10733}{arXiv:2603.10733}.

\bibitem{CH2} J. Cassaigne, R. Henry, \emph{Smooth sequences over two letters of same parity}, preprint, 2026,
\href{https://arxiv.org/abs/2611.38850v2}{arXiv:2611.38850v2}.

\bibitem{Dekking} F. M. Dekking, \emph{What is the long range order in the Kolakoski sequence?}, in: R. V. Moody (ed.), The Mathematics of Long-Range Aperiodic Order, NATO ASI Series C \textbf{489}, Kluwer, 1997, 115--125, \href{https://doi.org/10.1007/978-94-015-8784-6_5}{doi:10.1007/978-94-015-8784-6\_5}.

\bibitem{DDMS} J. D. Dixon, M. P. F. du Sautoy, A. Mann, D. Segal, \emph{Analytic pro-$p$ groups}, 2nd ed., Cambridge University Press, 1999.

\bibitem{Ejder} \"O. Ejder, \emph{Galois theory of quadratic rational functions with periodic critical points}, preprint, 2024, \href{https://arxiv.org/abs/2401.14862}{arXiv:2401.14862}.

\bibitem{EGKNU} \"O. Ejder, Z. Go\l{}aska, Y. Kara, L. Nienhaus, \"O. \"Ulkem, \emph{Arboreal Galois groups of a PCF map with strictly pre-periodic critical points}, preprint, 2026, \href{https://arxiv.org/abs/2605.22466v3}{arXiv:2605.22466v3}.

\bibitem{EKO} \"O. Ejder, Y. Kara, E. Ozman, \emph{Iterated monodromy group of a PCF quadratic non-polynomial map}, preprint, 2023, \href{https://arxiv.org/abs/2308.14867}{arXiv:2308.14867}.

\bibitem{FL} T. Finis, E. Lapid, \emph{An approximation principle for congruence subgroups}, J. Eur. Math. Soc., \href{https://doi.org/10.4171/JEMS/783}{doi:10.4171/JEMS/783}; arXiv:1308.3604.

\bibitem{GU} A. Garrido, J. Uria-Albizuri, \emph{Pro-$\mathcal C$ congruence properties for groups of rooted tree automorphisms}, Arch. Math. \textbf{112} (2019), \href{https://doi.org/10.1007/s00013-018-1278-6}{doi:10.1007/s00013-018-1278-6}; arXiv:1709.03899.

\bibitem{God} S. Godillon, \emph{Introduction to iterated monodromy groups}, preprint, 2014, \href{https://arxiv.org/abs/1403.0899}{arXiv:1403.0899}.

\bibitem{Henry} R. Henry, \emph{Complexity and minimality for substitutions and smooth words}, PhD thesis,
Aix-Marseille Universit\'e, 2026. \url{https://hal.science/tel-05785290}

\bibitem{JMPR} D. Jamet, I. Marcovici, L. Poirier, T. de la Rue, \emph{Frequency of patterns in smooth sequences
over the alphabet $\{1,3\}$}, preprint, 2026, \href{https://arxiv.org/abs/2604.11387}{arXiv:2604.11387}.

\bibitem{KT} B. Klopsch, A. Thillaisundaram, \emph{Normal subgroups of non-torsion multi-EGS groups}, preprint, 2025, \href{https://arxiv.org/abs/2509.08576}{arXiv:2509.08576}.

\bibitem{Kolakoski} W. Kolakoski, \emph{Self generating runs}, Problem 5304, Amer. Math. Monthly \textbf{72} (1965), 674.

\bibitem{Liu} Y. Liu (responsible person), \emph{The transformation groups of the Kolakoski sequence}, preprint, first version 26 December 2026, \href{https://hexagonmath.org/2612.08443v2}{Hexagon 2612.08443v2}.

\bibitem{Mac} N. MacAulay, \emph{Group theory of the Kolakoski sequence}, preprint, May 2026, \href{https://arxiv.org/abs/2605.14234}{arXiv:2605.14234}.

\bibitem{MWW1} A. C. Mitchell, J. J. Walton, M. F. Whittaker, \emph{Self-similarity and chain mixing of the full Kolakoski shift}, preprint, 2026,
\href{https://arxiv.org/abs/2611.06878v2}{arXiv:2611.06878v2}.

\bibitem{MWW2} A. C. Mitchell, J. J. Walton, M. F. Whittaker, \emph{The bizarre behaviour of smooth sequences over $\{1,8n\}$}, preprint, 30 December 2026, \href{https://arxiv.org/abs/2612.49060v1}{arXiv:2612.49060v1}.

\bibitem{Nek} V. Nekrashevych, \emph{Self-similar groups}, Mathematical Surveys and Monographs \textbf{117}, American Mathematical Society, 2005.

\bibitem{Oldenburger} R. Oldenburger, \emph{Exponent trajectories in symbolic dynamics}, Trans. Amer. Math. Soc. \textbf{46} (1939), 453--466.

\bibitem{PagM} J. Paglino, \emph{A proof of MacAulay's conjecture on the groups of iterated run-length decoding}, 2026, \href{https://hexagonmath.org/2612.09388}{Hexagon 2612.09388}.

\bibitem{PagG} J. Paglino, \emph{The Kolakoski run-length decoding group}, note, version 3.1, 2026, \path{results/structure/group-structure} in the repository of Section~\ref{sec:availability}.

\bibitem{PagQ} J. Paglino, \emph{Finite $2$-quotients and finite actions of the run-length decoding group: the exact level}, note, version 2, 2026, \path{results/structure/decoding-group-quotients} in the same repository.

\bibitem{Shen} B. Shen, \emph{The Kolakoski sequence and related conjectures about orbits}, Exp. Math. \textbf{29} (2020), no.~1, 54--65; \href{https://arxiv.org/abs/1702.08156}{arXiv:1702.08156}.

\end{thebibliography}
\end{document}